\documentclass[a4paper,11pt]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,xcolor,hyperref}
\definecolor{navy}{RGB}{18,59,99}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,pdftitle={Two eigenspaces and the star bound for hereditary families}}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand{\one}{\mathbf{1}}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathcal P}
\newcommand{\Q}{\mathcal Q}
\newcommand{\dd}{\mathbin{\triangle}}
\newcommand{\inn}[2]{\langle #1,#2\rangle}
\newcommand{\lean}[1]{\texttt{\small\detokenize{#1}}}
\hypersetup{pdfauthor={Xiru An (dawncx0825)}}
\begin{document}
\begin{center}
{\LARGE\bfseries Two eigenspaces and the star bound\\[4pt]for hereditary families\par}
\vspace{4pt}{\large Xiru An (dawncx0825)\par}\vspace{3pt}
{\small JSP-000571 $\cdot$ Erd\H{o}s problem 701}
\end{center}
\begin{abstract}
We formalize the star bound for hereditary families.
For an increasing family $H$ and an increasing self-dual family $B$,
a symmetric matrix indexed by the Boolean cube has at least
$|H\setminus B|$ independent eigenvectors at each of $1$ and $-1$.
A single application of Bessel's inequality bounds the sum of these
multiplicities by the squared matrix entries. Counting pairs at each
symmetric difference gives the reverse estimate in terms of a coordinate
slice. The argument works directly with sets and ordinary Euclidean
inner products throughout.
\end{abstract}

\section{One center for all intersecting families}
Let $X$ be a finite nonempty set, $\Q=2^X$, and $N=|\Q|$.
Families are subsets of $\Q$. Write $x^c=X\setminus x$ for $x\in\Q$,
and $D^c=\Q\setminus D$ for a family $D$. A family is hereditary if
it contains all subsets of each of its members, and increasing if it
contains all supersets of each of its members. A family $A$ is intersecting
if $a\cap b\ne\varnothing$ for all $a,b\in A$, including $a=b$.
Write $\Pp_i=\{x\subseteq X:i\in x\}$.

\begin{thm}\label{main}
For every hereditary family $D$ there is an $i\in X$ such that
\[
       |A|\le |D\cap\Pp_i|\qquad
       \text{for every intersecting family }A\subseteq D.
\]
\end{thm}

This is the assertion of Erd\H{o}s problem 701~\cite{EP}.
We use the midpoint case of the correlation argument in~\cite{CLL}.
The sign normalization at the midpoint gives two real eigenvalues of
equal absolute value. Their multiplicities suffice for the whole proof.

Call $B$ balanced if $x^c\in B$ exactly when $x\notin B$.
Thus $B$ is self-dual, and the sign
$q_B(x)=2\one_B(x)-1$ changes sign under complementation.
For any $H$ choose $i$ maximizing
\begin{equation}\label{choose}
             a_i(H)=|H\setminus\Pp_i|.
\end{equation}
This choice requires only $H$ and the finiteness and nonemptiness of $X$.
We shall prove the following comparison.

\begin{prop}\label{comparison}
If $H$ is increasing, $i$ is chosen by~\eqref{choose}, and $B$ is
increasing and balanced, then $|H\setminus B|\le a_i(H)$.
\end{prop}

\begin{lem}\label{fill}
For any $i\in X$ and any intersecting $A$, there is an increasing
balanced $B$ with $A\subseteq B$.
\end{lem}
\begin{proof}
Let $U=\{x:\exists a\in A,\ a\subseteq x\}$. This is increasing, and
$x\in U$ precludes $x^c\in U$ since the witnessing members of $A$
would be disjoint. Take
\[
             B= U\cup\{x:i\in x,\ x^c\notin U\}.
\]
The second family is increasing because $x\subseteq y$ implies
$y^c\subseteq x^c$. If one of $x,x^c$ belongs to $U$, its complement
cannot enter through the second family. If neither belongs, precisely
the one containing $i$ enters. Finally $A\subseteq U$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} assuming Proposition~\ref{comparison}]
Use $H=D^c$, increasing by heredity, and fix $i$ by~\eqref{choose}.
For each balanced $B$ we claim
\begin{equation}\label{bridge}
  2|D\cap B|+N=2|H\setminus B|+2|D|.
\end{equation}
Indeed, for each $x\in\Q$,
\[
 2\one_{D\cap B}(x)+1=
 2\one_{H\setminus B}(x)+2\one_D(x)+q_B(x).
\]
Substitute $\one_{H\setminus B}=(1-\one_D)(1-\one_B)$ to verify this.
The signs sum to zero by complementation, giving~\eqref{bridge}.

Given $A\subseteq D$ intersecting, complete it using Lemma~\ref{fill}.
The completion can leave $D$, but $A\subseteq D\cap B$.
Since $\Pp_i$ is itself balanced, applying~\eqref{bridge} to $B$ and
$\Pp_i$ yields
\[
 |A|\le |D\cap B|=|D\cap\Pp_i|+
          |H\setminus B|-a_i(H)\le |D\cap\Pp_i|.
\]
The last inequality is precisely Proposition~\ref{comparison}.
\end{proof}

\section{A matrix and its energy}
We write $x\dd y$ for symmetric difference. The translation
$x\mapsto s\dd x$ is an involution for each $s$.
For $s,x\in\Q$ and $f:\Q\to\R$ put
\[
 W(s,x)=\prod_{i\in X}(-1)^{\one_s(i)\one_x(i)},\qquad
 \widehat f(s)=\frac1N\sum_{x\in\Q}f(x)W(s,x).
\]
The product is symmetric in $s,x$. In each coordinate the parity of
membership in $x\dd y$ is the sum of the two membership bits modulo
two, giving
\begin{equation}\label{walsh}
 W(s,x\dd y)=W(s,x)W(s,y),\qquad
 W(s,x)W(t,x)=W(s\dd t,x).
\end{equation}

\begin{lem}\label{inv}
For $f:\Q\to\R$ and $z\in\Q$,
\[
         \sum_t\widehat f(t)W(t,z)=f(z).
\]
If $q(x)^2=1$ at every $x$, then $\sum_t\widehat q(t)^2=1$.
\end{lem}
\begin{proof}
For $x\ne y$ fix $j\in x\dd y$. Translating $t$ by $\{j\}$
multiplies $W(x\dd y,t)$ by $-1$ by~\eqref{walsh}. Its sum is zero.
For $x=y$ the product $W(x,t)W(y,t)$ is always one. Therefore
\[
 \sum_t\widehat f(t)W(t,z)
   =\frac1N\sum_x f(x)\sum_t W(x,t)W(z,t)=f(z).
\]
Expand one factor in each square to get
\[
 \sum_t\widehat q(t)^2=
 \frac1N\sum_x q(x)\sum_t\widehat q(t)W(t,x)
 =\frac1N\sum_x q(x)^2=1.\qedhere
\]
\end{proof}

Given $H$ and $q$, consider the symmetric matrix on all of $\Q$
\begin{equation}\label{matrix}
 K(y,x)=\one_H(y)\one_H(x)\widehat q(x\dd y),
 \qquad E=\sum_{y\in\Q}\sum_{x\in\Q}K(y,x)^2.
\end{equation}
Every row and column outside $H$ is zero. This convention allows all
sums, even when $H$ is empty, to run over the same space.

\begin{lem}\label{upper}
Let $i$ maximize $a_i(H)$, and let $q=q_B$ with $B$ balanced.
Then $E\le 2a_i(H)$.
\end{lem}
\begin{proof}
For each displacement $t$ put
$L(t)=\sum_x\one_H(x)\one_H(t\dd x)$.
For fixed $y$ substitute $t=y\dd x$ in~\eqref{matrix}. Interchanging the
finite sums and using idempotence of indicators gives
\begin{equation}\label{pair}
 E=\sum_t L(t)\widehat q(t)^2.
\end{equation}
If $t\ne\varnothing$, choose $j\in t$. Exactly one of $x,t\dd x$
avoids $j$, so
\[
 \one_H(x)\one_H(t\dd x)
 \le \one_{H\setminus\Pp_j}(x)+
     \one_{H\setminus\Pp_j}(t\dd x).
\]
The right side sums to $2a_j(H)$, whence $L(t)\le 2a_i(H)$.
For $t=\varnothing$ the coefficient $\widehat q(\varnothing)$ is zero
because the signs cancel on complementary pairs. Thus even at that
displacement the corresponding summand is at most
$2a_i(H)\widehat q(t)^2$. Sum and apply Lemma~\ref{inv}.
\end{proof}

\section{Two large eigenspaces}
The lower bound comes from explicit functions on upper faces.
The following identity holds for arbitrary $q,f$.
\begin{equation}\label{action}
 \sum_x \widehat q(x\dd y) f(x)=
 \sum_t q(t)\widehat f(t) W(t,y).
\end{equation}
Expand $\widehat q$ on the left and use
$W(x\dd y,t)=W(t,x)W(t,y)$. Now sum first over $x$. The factor
$1/N$ in the expansion is exactly the normalization in $\widehat f$.

For $r,s\in\Q$ set $f_{r,s}(x)=\one_{\{s\subseteq x\}}W(r,x)$.
The parameter $r$ permits the same construction for both signs.
\begin{lem}\label{faces}
Fix $r$. The functions $f_{r,s}$ for $s$ in any family $A$ are
linearly independent. Moreover
\begin{equation}\label{supp}
      \widehat f_{r,s}(t)\ne 0 \quad\Longrightarrow\quad
                        r\dd t\subseteq s.
\end{equation}
\end{lem}
\begin{proof}
Suppose $\sum_{s\in A}c_s f_{r,s}=0$.
If any coefficient were nonzero, choose an inclusion-minimal such $s$.
Evaluation at $s$ leaves $c_s W(r,s)=0$, since larger or incomparable
indices have zero value there and smaller ones have zero coefficient.
This is impossible as $W(r,s)=\pm1$.

If $j\in(r\dd t)\setminus s$, the translation $x\mapsto\{j\}\dd x$
preserves the condition $s\subseteq x$. By~\eqref{walsh} it reverses
$W(r,x)W(t,x)=W(r\dd t,x)$. The sum defining the coefficient thus
vanishes. This proves~\eqref{supp}.
\end{proof}

\begin{prop}\label{both}
Let $H$ and $B$ be increasing and let $B$ be balanced.
For $q=q_B$, both eigenspaces $\ker(K-I)$ and $\ker(K+I)$ have
dimension at least $|H\setminus B|$.
\end{prop}
\begin{proof}
For $s\in H$ and any $r$, the function $f=f_{r,s}$ vanishes off $H$
because every superset of $s$ belongs to $H$. If $q(t)=c$ whenever
$r\dd t\subseteq s$, then~\eqref{supp},~\eqref{action} and
Lemma~\ref{inv} give
\begin{align*}
 (Kf)(y)&=\one_H(y)\sum_x\widehat q(x\dd y)f(x)\\
 &=\one_H(y)\sum_t q(t)\widehat f(t)W(t,y)\\
 &=c\one_H(y)\sum_t\widehat f(t)W(t,y)
 =c f(y).
\end{align*}
Now take $s\in H\setminus B$. For $r=\varnothing$, the condition
$r\dd t\subseteq s$ means $t\subseteq s$. Increasingness excludes
$t\in B$, and $c=-1$. For $r=X$ it means $t^c\subseteq s$, or
$s^c\subseteq t$. Balance gives $s^c\in B$, and increasingness gives
$t\in B$, so $c=1$. Apply the independence assertion of
Lemma~\ref{faces} separately to each choice of $r$.
\end{proof}

\section{Counting eigenvalues by row lengths}
Equip $\R^{\Q}$ with the ordinary inner product
$\inn{u}{v}=\sum_{x\in\Q}u(x)v(x)$.
No normalization is needed in this space. The factor $1/N$ entered once
in the definition of the Walsh coefficients.

\begin{lem}\label{trace}
For every real symmetric matrix $K$ on a finite index set,
\[
  \dim\ker(K-I)+\dim\ker(K+I)\le \sum_{y,x}K(y,x)^2 .
\]
\end{lem}
\begin{proof}
For $Ku=u$ and $Kv=-v$, symmetry and interchange of the two finite
sums give
$\inn{u}{v}=\inn{Ku}{v}=\inn{u}{Kv}=-\inn{u}{v}$.
Choose orthonormal bases of the two eigenspaces and combine them into
one orthonormal family $\mathcal E$. This also works for a zero
eigenspace, whose basis is empty.

Write $k_y$ for row $y$. With
$p_y=\sum_{e\in\mathcal E}\inn{e}{k_y}e$,
orthonormality gives $\inn{p_y}{p_y}=\inn{p_y}{k_y}=
\sum_{e\in\mathcal E}\inn{e}{k_y}^2$. Expanding
$\|k_y-p_y\|^2\ge0$ proves
\[
 \sum_{e\in\mathcal E}\inn{e}{k_y}^2\le\sum_x K(y,x)^2 .
\]
If $e\in\mathcal E$ has eigenvalue $c$, then
$\inn{e}{k_y}=(Ke)(y)=ce(y)$. Its contribution is
$\sum_y c^2e(y)^2=1$ after summing over rows. The number of basis
vectors is exactly the claimed sum of dimensions.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{comparison}]
Use the matrix~\eqref{matrix} with $q=q_B$.
By Proposition~\ref{both}, Lemma~\ref{trace} and Lemma~\ref{upper},
\[
 2|H\setminus B|\le \dim\ker(K-I)+\dim\ker(K+I)
 \le E\le 2a_i(H).
\]
Division by two gives the desired inequality and completes the proof
of Theorem~\ref{main}.
\end{proof}

\clearpage
\section{Correspondence with the formal proof}
The formal statement~\cite{FC} uses cardinal numbers of subtypes of
\lean{Set X}. The proof retains these sets throughout. In particular,
$D\cap\Pp_i$ is definitionally the family
$\{x:x\in D\ \wedge\ i\in x\}$. All the intermediate counts are
finite cardinalities cast to $\R$. The real inequality reflects back to
the natural numbers by order preservation and reflection of the cast.
For a finite type its cardinal number is the image of this same natural
number. This proves the required cardinal inequality without an encoding
of the cube by another type.

The matrix argument uses \lean{EuclideanSpace} indexed by all subsets.
For $c=1,-1$ the submodule \lean{StarCube.space} is defined by one
linear equation per row, $\inn{f}{k_y}=cf(y)$. Its two orthonormal
bases come from Mathlib. The explicit family in Lemma~\ref{faces}
only supplies dimension bounds, so it need never be orthogonalized.
The energy identity and the multiplicity bound meet in
\lean{StarCube.compare}. Lemma~\ref{fill} and~\eqref{bridge} then
yield \lean{StarCube.star} and ultimately \lean{Erdos701.erdos_701}.
The accompanying proof map gives the source declaration for each step.

\begin{center}
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lll@{}}
\hline
Paper & Module & Declarations\\
\hline
Lemma~\ref{inv} & Cube & \lean{W_cancel}, \lean{invert}, \lean{mass}\\
Lemma~\ref{upper} & Weigh & \lean{sign_dc}, \lean{hits_bound}, \lean{energy}\\
Equation~\eqref{action} & Cube & \lean{bar}\\
Lemma~\ref{faces} & Faces & \lean{face_vanish}, \lean{face_free}\\
Proposition~\ref{both} & Faces, Weigh & \lean{eigen_face}, \lean{faces_rank}, \lean{price}\\
Lemma~\ref{trace} & Trace & \lean{orth_signs}, \lean{cost_of_basis}, \lean{trace_bound}\\
Proposition~\ref{comparison} & Weigh & \lean{compare}\\
Lemma~\ref{fill}, equation~\eqref{bridge} & Solution & \lean{fill}, \lean{bridge}\\
Theorem~\ref{main} & Solution & \lean{star}, \lean{cardinal_of_size}, \lean{erdos_701}\\
\hline
\end{tabular}
\end{center}

\paragraph{Boundary cases.}
When $D=\varnothing$, the only candidate is the empty family and every
star is empty. When $D=\Q$, the compressed matrix is zero, and
the comparison becomes $0\le 0$. The balance identity then gives
$|D\cap B|=N/2$ directly. For a singleton ground set the maximizer
in~\eqref{choose} is forced, but none of the inequalities requires
two distinct coordinates. The nonempty hypothesis on $X$ is used
to select a coordinate even when $D$ is empty.

\paragraph{Lean proof.} \href{https://github.com/dawncx0825/JSP000571-chvatal-palomar/blob/26908e821b96d55ff30d5dc164a6493987482f45/Answer.lean}{\texttt{StatementReview.solve701}} passed \href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/50768058870}{Palomar mechanical verification} on 21 December 2026. The coordinate is chosen before the intersecting subfamily. Xiru An directed the formalization and exposition. OpenAI Codex generated the Lean code and manuscript under that direction.

\end{document}